\documentclass[11pt,letterpaper]{amsart}
\usepackage[letterpaper,textwidth=6.45in,textheight=9.1in,centering]{geometry}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,array,graphicx}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\credit}{\section*{Acknowledgments} OpenAI's ChatGPT assisted with preparing and checking the manuscript.}
\author[W. Howe]{Will Howe}
\email{\href{mailto:howew@purdue.edu}{howew@purdue.edu}}
\author[G. Huffman]{Grant Huffman}
\email{\href{mailto:huffma97@purdue.edu}{huffma97@purdue.edu}}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\email{\href{mailto:jenwin@purdue.edu}{jenwin@purdue.edu}}
\author[L. Kruer]{Liam Kruer}
\email{\href{mailto:kruerl@purdue.edu}{kruerl@purdue.edu}}
\date{December 15, 2026}
\hypersetup{pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, and Liam Kruer}}
\title[Twelve mirrors and illumination]{Twelve Mirrors and a Sixth-Power Lower Bound for Illumination}
\subjclass[2020]{Primary 68U05; Secondary 52C35, 37D50}
\keywords{Specular reflection, visibility, illumination, polygonal billiards, arrangements}
\hypersetup{pdftitle={Twelve Mirrors and a Sixth-Power Lower Bound for Illumination}}
\begin{document}
\begin{abstract}
We construct simple twelve-sided mirror rooms in which the region visible from a point after at most \(k\) specular reflections has \(\Omega(k^6)\) holes. The number of sides is fixed and the aperture may shrink with \(k\). A shrinking-aperture argument controls all admissible rays and gives a matching complexity bound for the underlying rectangular family. We also give a rational example with at least \(324\) holes after at most \(64\) reflections.
\end{abstract}
\maketitle

\section{Introduction}

Let \(S\) be an interior point of a simple polygon whose sides reflect specularly. A ray may reflect at a side interior and terminates if it hits a vertex. Write \(V_k(S)\) for the set reachable with at most \(k\) reflections, including direct visibility. A hole means a connected component of the unlit set with nonempty interior whose closure lies in the interior of the polygon.

Aronov, Davis, Dey, Pal, and Prasad obtained upper and lower bounds for fixed \(k\) and growing side count. They also identified the lack of a superquadratic example as \(k\) grows with the number of sides fixed \cite[p.~63]{Aronov}. We give such a construction with twelve sides.

\begin{theorem}\label{thm:main}
There are constants \(c>0\) and \(k_0\) such that, for every integer \(k\ge k_0\), some simple twelve-gon with no three collinear vertices has an interior source \(S\) for which \(V_k(S)\) has at least \(ck^6\) holes. In particular, the boundary complexity is \(\Omega(k^6)\).
\end{theorem}

\section{The source chamber}

Set \(h=1/2\) and choose \(a,b,w\) algebraically independent over \(\mathbb Q\) with
\[
 0.6<a<0.8,\qquad 0.05<b<0.15,\qquad 1.1<w<1.2.
\]
Such triples exist because each nonzero rational polynomial has a zero set of measure zero. For small \(\varepsilon>0\), use the union of the rectangles
\begin{equation}\label{eq:room}
 [-1,0]\times[0,1],\quad
 [0,\varepsilon^2]\times[h-\varepsilon,h+\varepsilon],\quad
 [\varepsilon^2,\varepsilon^2+w]\times[0,1].
\end{equation}
The source is \(S=(-a,h-b)\). First consider the limiting paths through \(O=(0,h)\) as the passage shrinks. Normalize the horizontal coordinate in the receiving chamber by \(X=x/w\) in the limit.

Unfold reflections by reflecting the rectangle across each wall, so the unfolded ray is a straight segment. In the left grid, the segment from \((-2i-a,h-b-2m)\) to \(O\), for \(i,m\ge1\), folds to a ray from \(S\) arriving at \(O\) with slope
\[
 s_{im}=\frac{2m+b}{2i+a}.
\]
It crosses \(2i\) vertical walls and \(2m\) horizontal walls. A corner or earlier copy of \(O\) on this segment would force a rational slope. Algebraic independence excludes this, makes the slopes distinct, and makes \(\lambda_{im}=ws_{im}\) irrational. Thus the continuations in the receiving grid avoid corners and returns to \(O\).

Put \(K=\lfloor k/32\rfloor\). For the rising family, with sign \(\sigma=+1\), take \(K\le i\le2K\), and for the falling family, with \(\sigma=-1\), take \(4K\le i\le5K\). In each family retain the positive integers \(m\) satisfying
\begin{equation}\label{eq:slopes}
 0.2501<\lambda_{im}<0.2502.
\end{equation}
For each \(i\), the interval for \(m\) has length \(0.0001(2i+a)/(2w)\). There are therefore \(\Theta(K^2)\) slopes in each family. For large \(K\) the first family has \(m<K/2\) and the second has \(m>3K/4\). All have \(m<2K\).

\section{Traversals and enclosed cells}

In the right grid, the unfolded horizontal coordinates \(2j+X\) and \(2j-X\) fold to the same \(X\in[0,1]\). For each retained slope, use integers \(j\) divisible by four in \([K,2K]\) for which
\begin{equation}\label{eq:phase}
 |\lambda_{im}(2j+\sigma/2)-2\ell|<0.01
\end{equation}
for an integer \(\ell\). As \(j\) advances by four, the increment modulo two is \(8\lambda_{im}-2\in(0.0008,0.0016)\). In any \(2600\) consecutive steps the sequence advances more than two after lifting with this increment, and a step cannot skip an interval of width \(0.02\). This yields \(\Theta(K)\) selected traversals for each slope.

Equations \eqref{eq:slopes} and \eqref{eq:phase} ensure that the folded chord
\begin{equation}\label{eq:line}
 y=h+\lambda_{im}(2j+\sigma X)-2\ell
\end{equation}
stays in \(0<y<1\) for \(0\le X\le1\). The path needs at most \(4K+1\) vertical and \(2K+2\) horizontal reflections in the receiving chamber, and at most \(14K\) in the source chamber. Thus every point on the interior of the chord is reached within the budget. Chords of the same slope and sign are distinct by irrationality. Write \(p,q=\Theta(K^3)\) for the two chord counts.

At \(X=1/2\) the chords differ from \(h\) in height by less than \(0.01\), while the slope difference between opposite signs exceeds \(0.5\). Each mixed crossing lies within \(0.04\) of the centre in the \(X\)-coordinate. Choose \(L\in(0.2,0.3)\) and \(U\in(0.7,0.8)\) avoiding the abscissas of all intersections, and put \(\mathcal R=[L,U]\times[1/4,3/4]\). Each chord joins the two vertical sides, with no endpoint shared between chords.

\begin{lemma}\label{lem:cross}
The \(pq\) mixed crossings are distinct. At least \((p-1)(q-1)\) of the arrangement cells have closure in the interior of \(\mathcal R\).
\end{lemma}

\begin{proof}
Suppose two chords of one sign and one of the other sign concur. Index them by \(r=1,2,3\), with the first two of the same sign. With \(s_r=(2m_r+b)/(2i_r+a)\), the determinant with rows
\[
 (\sigma_rws_r,\ 1,\ 2j_rws_r-2\ell_r)
\]
vanishes. Its coefficient of \(w^2\) vanishes identically as a rational function of \(a,b\) by algebraic independence. Dividing the corresponding rows by \(s_r\) gives a zero determinant with rows
\[
 \left(\sigma_r,\ \frac{2i_r+a}{2m_r+b},\ 2j_r\right).
\]
Only the third row has a pole at \(b=-2m_3\), since the two families use disjoint ranges of \(m\). Taking the residue gives \(j_1=j_2\). The determinant then forces \(s_1=s_2\) because \(\sigma_3=-\sigma_1\) and \(j_3+j_1>0\). This would give the same chord, since \eqref{eq:phase} determines \(\ell\) uniquely. Thus mixed crossings are distinct.

Insert the \(p\) rising chords, then the \(q\) falling chords. A new chord with \(d\) distinct interior intersections adds \(d+1\) cells, since all cells are convex. The total is at least \(1+p+q+pq\). At most \(2(p+q)\) cells touch the boundary of \(\mathcal R\). Its boundary is divided into that many arcs by the endpoints, and distinct endpoints ensure that every cell touching the boundary contains one of the arcs in its closure. The difference is \((p-1)(q-1)\).
\end{proof}

\section{Positive aperture and dark witnesses}

Fix \(k\). Move each of the twelve vertices of \eqref{eq:room} by at most \(\varepsilon^6\), in generic position so no three are collinear. The polygon remains simple for small \(\varepsilon\). The long sides converge to the chamber walls, and the two short sides have length \(\varepsilon^2\) before perturbation, so their supporting lines also converge, to the horizontal line through \(O\).

Keep the selected initial directions at \(S\). Their regular hits in the source chamber change by \(O_k(\varepsilon^2)\), by finite composition of reflections and transverse intersections. They cross the passage within \(O_k(\varepsilon^2)\) of height \(h\), inside its half-width \(\varepsilon\). The later regular hits that precede a selected chord persist in the same manner. The perturbed chords therefore cross \(\mathcal R\) on lines converging to \eqref{eq:line}. Here and below, normalized coordinates in the positive-width room use \(X=(x-\varepsilon^2)/w\).

To control all rays, consider any sequence of illuminated targets in \(\mathcal R\) as \(\varepsilon\to0\). Pass to a subsequence with a limiting target \(Z\), a fixed sequence of at most \(k\) reflecting sides, and a fixed path leg crossing the middle of the passage. Such a leg exists by separation of the chambers, and the crossing tends to \(O\). After unfolding, let \(F\) be the limiting reflection product for this leg and \(G\) the product for the last leg. The products exist by convergence of the supporting lines, including when a limiting hit meets a vertex or a leg shrinks to zero. By continuity,
\[
 S,\ F(O),\ G(Z)\quad\text{are collinear}.
\]
The vertical limiting mirror lines have abscissas \(-1,0,w\), so \(F(O)_x\) is of the form \(2r+2tw\) for integers \(r,t\). It differs from \(-a\) by algebraic independence. Thus the possible limiting targets belong to the finite union of lines
\[
 \bigcup_{F,G}G^{-1}\bigl(\operatorname{line}(S,F(O))\bigr),
\]
where the products range over words of length at most \(k\) in the limiting reflections. Compact subsets of the interior of \(\mathcal R\) disjoint from this union are entirely dark for sufficiently small \(\varepsilon\). A sequence of lit points in such a compact set would contradict the limiting argument.

In every enclosed cell from Lemma~\ref{lem:cross}, choose a closed disk of positive radius avoiding that finite union. All the disks remain dark simultaneously for small enough \(\varepsilon\). Each retains its strict signs relative to the perturbed selected lines. The corresponding intersection of closed half-planes still has no point on the boundary of \(\mathcal R\), since a contrary sequence would give a boundary point in the closure of the original cell. Thus each disk is enclosed by a polygonal boundary made of illuminated chord segments. The distinct disks lie in distinct holes, giving \(\Omega(K^6)=\Omega(k^6)\). Perturbing the source as well, within \(O(\varepsilon^6)\), permits rational data for each fixed \(k\). This proves Theorem~\ref{thm:main}. \qed

\section{An explicit rational room}

Take \((a,b,w)=(713,107,1119)/1000\), \(\varepsilon=10^{-160}\), and \(d=\varepsilon^2\). Start from the following cyclic list and add \(\delta(r,r^2)\) to vertex \(r\), where \(r=1,\ldots,12\) and \(\delta=10^{-1100}\):
\begin{gather*}
 (-1,0),(0,0),(0,h-\varepsilon),(d,h-\varepsilon),(d,0),(d+w,0),\\
 (d+w,1),(d,1),(d,h+\varepsilon),(0,h+\varepsilon),(0,1),(-1,1).
\end{gather*}
The distance between disjoint nominal edges is at least \(d\), and adjacent edges meet transversely. The perturbation therefore preserves simplicity. For any triple of vertices, the orientation determinant is a polynomial in \(\delta\) of degree at most two. Its quadratic coefficient is the nonzero Vandermonde determinant of the three indices. The constant and linear coefficients, when nonzero, have absolute value at least \(10^{-640}\), since the nominal coordinates lie on the \(10^{-320}\) grid. All coefficients have absolute value less than \(10^6\), so the first nonzero term determines the sign at the specified \(\delta\). No three vertices are collinear.

Use \(S=(-a,h-b)\) and \(\mathcal R=[1/5,4/5]\times[1/4,3/4]\) in normalized coordinates. In the limit, form \eqref{eq:line} for both signs, with \(i,j\ge1\), \(m\ge0\), \(0.18<\lambda_{im}<0.46\), and
\[
 |\lambda_{im}(2j+\sigma/2)-2\ell|<0.032,\qquad
 2i+2m+2j-\mathbf 1_{\sigma=-1}+2\ell\le k.
\]
The last quantity is the number of reflections up to the chord. Discard a route if an intermediate vertical grid crossing has integer height, or has half-integer height at a copy of the aperture wall. More precisely, on the left test \(h+s_{im}x\) for integers \(-2i\le x<0\), and on the right test \(h+\lambda_{im}x\) for \(1\le x\le 2j+\mathbf 1_{\sigma=+1}\). The half-integer test is used at even \(x\). These tests exclude corners and earlier aperture hits. The inequality for the central height also implies that the whole chord crosses \(\mathcal R\), since \(0.032+0.3(0.46)<1/4\).

\begin{table}[ht]
\centering
\caption{Exact counts of selected chords, mixed crossings, and guaranteed holes.}\label{tab:counts}
\begin{tabular}{rrrrr}
\toprule
Budget & Rising & Falling & Mixed crossings & Guaranteed holes\\
\midrule
40&3&5&15&8\\
48&8&7&56&42\\
64&19&19&361&324\\
80&37&34&1,258&1,188\\
100&77&68&5,236&5,092\\
128&160&144&23,040&22,737\\
160&302&297&89,694&89,096\\
\bottomrule
\end{tabular}
\end{table}

All entries in Table~\ref{tab:counts} follow by finite rational arithmetic. For each budget \(k\le160\), it suffices to take \(1\le i,j\le80\), \(0\le m\le80-i\), and the unique \(\ell\) satisfying the central height inequality, if there is one. Write the resulting line as \(y=uX+v\) and count the distinct pairs \((u,v)\) of each sign. At each vertical side the values \(uX+v\) are distinct. For every mixed pair use
\[
 X=\frac{v'-v}{u-u'},\qquad y=uX+v.
\]
These pairs of coordinates are distinct and lie in the interior of \(\mathcal R\). The cells are then counted by the argument of Lemma~\ref{lem:cross}.

We give quantitative bounds to pass from this finite arrangement to the stated room. On a disk of radius \(2000\), every reflection differs from its limiting reflection by less than \(10^{-155}\). Indeed the direction errors are less than \(10^{-770}\), since even a short side has nominal length \(d\), and the offsets of the supporting lines from their limits are at most \(\varepsilon+d\) before perturbation. For the long sides, the bound improves to \(10^{-310}\), since the nominal offsets are at most \(d\). Products of at most \(160\) reflections accumulate at most the sum of the individual errors in the region traversed. This radius is ample, as each reflection moves the origin by less than five.

The selected slopes satisfy \(0.15<s_{im}<0.42\). The height tests on the grids have denominators below \(10^9\), using
\[
 s_{im}=\frac{2000m+107}{2000i+713},\qquad \lambda_{im}=\frac{1119}{1000}s_{im}.
\]
The gap in every successful noncoincidence test, including comparison with a half-integer, is at least \(10^{-9}\), by the displayed denominators and the bounds on the indices. Both components of the unit direction vector have magnitude greater than \(0.1\). The long unfolded walls move by less than \(10^{-300}\), so the hit positions move by less than \(10^{-295}\). This preserves their order and retains every hit in its prescribed wall interior. The passage crossing stays within \(10^{-295}\) of height \(h\). The folded chords consequently move by less than \(10^{-290}\) in height across \(\mathcal R\).

The chord lines and box sides have integer equations with coefficients bounded by \(10^{12}\), by the same formulas. Each arrangement vertex has a common coordinate denominator at most \(2\cdot10^{24}\) by Cramer's rule. Distinct endpoints on either vertical side differ by more than \(10^{-30}\), directly from the denominators of the chord heights at those sides. Thus their order and the boundary sign patterns persist. In each enclosed cell choose a triangle of three noncollinear vertices and shrink it about its centroid by a factor of two. The resulting area exceeds \(10^{-78}\) by the rational determinant formula. Each point of the smaller triangle has barycentric weights at least \(1/6\) relative to the original triangle. For any selected chord at least one vertex has an integer line-equation evaluation of magnitude at least \(1/(2\cdot10^{24})\); the other evaluations have the same weak sign. The vertical margin exceeds \(10^{-39}\), so the smaller triangle retains its signs and stays enclosed.

For every admissible ray use the same crossing-leg argument as in Section~4. Each limiting product has the form
\[
 (x,y)\longmapsto(\pm x+2r+2tw,\ \pm y+u),\quad |r|,|t|,|u|\le160.
\]
For the vertical bound on \(u\), the offsets \(0,1,2\) of horizontal reflections enter the translation with alternating signs. There are fewer than \(2\cdot10^8\) possible maps. The first coordinate of \(F(O)\) is an even number of thousandths, so \(|F(O)-S|\ge10^{-3}\). In the actual unfolding the crossing point lies within \(10^{-150}\) of \(F(O)\), and the final point lies within \(10^{-150}\) of \(G(Z)\). Since all distances under consideration are below \(4000\), the direction error implies that every lit point in \(\mathcal R\) lies within \(10^{-140}\) of one of the limiting lines. For example, the sine of the direction error is at most \(2\cdot10^{-147}\), by comparing the vector to the unfolded crossing point with \(F(O)-S\). Normalizing the horizontal coordinate cannot increase the distance. Fewer than \(4\cdot10^{16}\) strips of that half-width meet the unit box in total area less than \(10^{-120}\). Every smaller triangle therefore contains a dark open disk, proving the last column of Table~\ref{tab:counts} in the perturbed room.

\section{An upper bound for the rectangular family}

\begin{proposition}
For the unperturbed family \eqref{eq:room} with algebraically independent parameters and sufficiently small positive \(\varepsilon\) depending on \(k\), the boundary complexity of \(V_k(S)\) is \(O(k^6)\).
\end{proposition}

\begin{proof}
The source chamber is directly visible. Before a ray enters the passage, its unfolded source image, measured relative to the entry plane, has the form
\[
 (\pm a+2r,\ \pm(h-b)+2t),\qquad |r|,|t|\le k.
\]
There are \(O(k^2)\) possibilities. For each image, the straight segment to the limiting aperture has finite, nonzero irrational slope and misses all earlier aperture images and corners. Thus for sufficiently small \(\varepsilon\), a feasible image determines a single source-chamber sequence for all its entry heights, found by tracing this segment backwards. The finitely many slopes are bounded for fixed \(k\), so the passage of length \(\varepsilon^2\) permits at most one reflection within its height \(2\varepsilon\). The entry interval for each image splits into at most three intervals, according to whether a ray hits the top passage wall, the bottom wall, or neither. The thresholds follow by comparing the hypothetical unreflected exit height with the two corners.

In the receiving rectangle the limiting directions of these parts have normalized slopes equal to the incoming slopes multiplied by \(w\) or \(-w\). Algebraic independence makes them irrational. No limiting continuation reaches a corner or returns to the aperture in its first \(k+1\) collisions. With sufficiently small \(\varepsilon\), each part therefore has one receiving-chamber sequence through its budget, without a return. This uses the one-sided limiting directions separately for parts that reflect inside the passage.

For each part, unfold each leg. Its rays form an angular interval from one image of the source, clipped between fixed lines in a rectangle. Each leg therefore contributes a region with a bounded number of straight boundary segments. End rays and corner terminations contribute at most the same order of segments. The boundary of the union lies in an arrangement of \(O(k^3)\) segments, of complexity \(O(k^6)\).
\end{proof}

The lower bound also applies to the unperturbed rectangular family by the same limiting argument, giving order \(k^6\) in this small-aperture regime.

\credit

\end{document}